%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Eulerian enumeration of EW-tableaux by zero-columns},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05A05, 05A19, 05C20, 68V20},
  pdfkeywords={EW-tableaux, Eulerian numbers, Ferrers graphs, acyclic orientations, excedances, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Eulerian enumeration of EW-tableaux by zero-columns]{Eulerian enumeration of EW-tableaux by zero-columns}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/ew-tableaux-zero-columns}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-04-000024, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Selig, Smith and Steingr\'imsson conjectured that EW-tableaux of size $n$ with $k$ columns containing a zero are counted by Eulerian numbers $A(n,k)$; we prove this for $n\ge 1$. Cutting their word $\Psi(T)$ after right-to-left minima into cycles gives a bijection $F(\Psi(T))$ carrying non-top rows, zero-columns and remaining columns to deficiency values, excedance values and fixed points. For $n\ge1$ and disjoint $A,B\subseteq[n]$, tableaux with zero-columns $X=A$ and non-top rows with a one $Y=B$ are as many as permutations with ascent tops $A$ and big-descent bottoms $B$. Class sizes match via a colouring proof of Greene--Zaslavsky: for adjacent vertices $u,v$ of a connected finite simple graph on at least $2$ vertices, acyclic orientations with unique source $u$ and unique sink $v$ are counted by its beta invariant. A committed Lean~4 receipt covers 4 of 4 main results (three theorems, one count corollary) and 4 of 4 abstract theorems (replay pending); the Ferrers-diagram match and $F(\Psi(T))=(\mathrm{DE}(\Psi(T)))^{-1}$ are written comparisons. We give no direct $(X,Y)$ bijection. Companion page and archive: \url{https://mathdiscoveries.org/results/ew-tableaux-zero-columns}.
\end{abstract}

\maketitle

\newcommand{\ub}{\_\allowbreak}
\newcommand{\lean}[1]{\texttt{#1}}

\section{Introduction and main results}\label{sec:intro}

An EW-tableau is a zero-one filling of a Ferrers diagram with three corner and row
conditions (Definition~\ref{def:ew}). Selig, Smith and Steingr\'imsson conjectured, after checking sizes through
$n=12$, that the tableaux with $k$ columns containing a zero are Eulerian in
number~\cite{sss2018}. Cutting their permutation word into cycles proves
this: the zero-columns become the destinations of the rising arrows.

Write $[n]=\{1,\ldots,n\}$, $X(T)$ for the labels of columns containing
a zero and $Y(T)$ for the labels of non-top rows containing a one.
There are $n!$ tableaux of size $n$ (rows plus columns less one) across all
shapes.

\begin{theorem}[Conjecture 53 of \cite{sss2018}]\label{thm:conj53}
  For every integer $n\ge 1$ and every integer $k\ge 0$, the number of
  EW-tableaux $T$ of size $n$ with exactly $k$ columns containing a 0, that
  is, with $|X(T)|=k$, equals the Eulerian number $A(n,k)$.
\end{theorem}

\begin{theorem}[One bijection, three sets]\label{thm:threesets}
  Let $n\ge 0$, and let $\tau=F\circ\Psi$ be the bijection from
  $\mathrm{EW}_n$ to the permutations of $\{1,\dots,n\}$ of
  Definition~\ref{def:tau}. For every $T\in\mathrm{EW}_n$, the set of labels
  of the rows of $T$ below the top row is $\{\tau(T)(x) : \tau(T)(x)<x\}$, the
  set $X(T)$ is $\{\tau(T)(x) : \tau(T)(x)>x\}$, and the set of labels of the
  columns of $T$ that contain no 0 is the set of fixed points of $\tau(T)$.
\end{theorem}

Selig, Smith and Steingr\'imsson~\cite{sss2018} already show that non-top rows
are excedance positions of $\sigma=\mathrm{DE}(\Psi(T))$ (Propositions~6
and~11) and all-one columns are its fixed points (Proposition~36). Together
with their pre-Algorithm~19 rule for $\sigma^{-1}$ (Algorithm~4.2 in arXiv~v2),
which matches $F(\Psi(T))$ pointwise, this already yields the three-set
correspondence and Eulerian count of Conjecture~53 mathematically. Our
contribution is a direct cycle-cut proof without $\mathrm{DE}$, the set-valued
$(A,B)$ theorem below, and a complete Lean~4 formalization. Keeping $Y$
alongside $X$ gives the second law.

\begin{theorem}[Set-valued law]\label{thm:setlaw}
  For every integer $n\ge 1$ and all disjoint subsets $A$ and $B$ of
  $\{1,\dots,n\}$, the number of $T\in\mathrm{EW}_n$ with $X(T)=A$ and
  $Y(T)=B$ equals the number of permutations $s$ of $\{1,\dots,n\}$ whose set
  of ascent tops is $A$ and whose set of big-descent bottoms is $B$.
\end{theorem}

\begin{corollary}[Count law]\label{cor:countlaw}
  For every integer $n\ge 1$ and all integers $j,k\ge 0$, the number of
  $T\in\mathrm{EW}_n$ with $|X(T)|=j$ and $|Y(T)|=k$ equals the number of
  permutations of $\{1,\dots,n\}$ with $j$ ascents and $k$ big descents.
\end{corollary}

An ascent top is the larger letter of an adjacent rise; a big-descent bottom
is the smaller of an adjacent fall skipping a value. First,
Section~\ref{sec:proofs} proves Theorems~\ref{thm:conj53}--\ref{thm:threesets}
via a shared word-cut statistic. Second, it proves Theorem~\ref{thm:setlaw} by
stripping sources, removing $n$ and matching graph terms. Third,
Section~\ref{sec:computation} gives finite checks.

\smallskip\noindent\textbf{Main results:} \val{main_lean} of \val{main_total} in Lean (\val{main_pct}\%: three main theorems and one count corollary; abstract theorems add Theorem~\ref{thm:gz}) $\cdot$ \val{main_cert} by certificate $\cdot$ \val{main_written} by written proof.

In the example of~\cite{sss2018} the word \texttt{p} of the box has three
pieces, with rising labels $\val{ex_rise}$, falling $\val{ex_fall}$ and fixed
$\val{ex_fix}$.

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Concept in Action \enspace$\cdot$\enspace Reading zero-columns\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
p = (1, 5, 8, 7, 3, 4, 2, 6)
rows = {b for a, b in zip(p, p[1:]) if a > b}
X = {a for i, a in enumerate(p) if a not in rows
     and any(b < a for b in p[i+1:] if b in rows)}
ends = [i+1 for i, a in enumerate(p) if a == min(p[i:])]
parts = [p[i:j] for i, j in zip([0] + ends, ends)]
rises = {b for q in parts for a, b in
         zip(q, q[1:] + q[:1]) if a < b}
assert rises == X
\end{Verbatim}
\end{paperbox}

\section{Tableaux, words and cycles}\label{sec:defs}
Write $S_n$ for the permutations of $[n]$, in one-line notation unless
cycles are indicated. Our labels $1,\ldots,n$ are Lean's $0,\ldots,n-1$ in
order; Lean's top row is \texttt{none}.

\begin{definition}[EW-tableau]\label{def:ew}
  For $n\ge0$, an \emph{EW-tableau of size $n$} specifies non-top rows
  $R\subseteq[n]$, columns $C=[n]\smallsetminus R$ and a bit $T(r,c)$
  in each cell $(r,c)$ with $r\in\{0\}\cup R$, $c\in C$ and $r<c$.
  Row $0$ is the top row.
  We require (1)~all its entries are ones, (2)~each $r\in R$ contains a zero
  and (3)~no two rows and two columns forming four cells have zeros on
  one diagonal and ones on the other. Write $\mathrm{EW}_n$ for this set.
  Any finite totally ordered set can replace $[n]$ if we adjoin a fresh
  top-row symbol below all labels (\texttt{EWTableauOn}, \texttt{EWTableau}).
\end{definition}

Reading the southeast border from northeast to southwest labels vertical steps
by rows and horizontal steps by columns, matching Definition~1
of~\cite{sss2018} (written comparison). Lean sets off-board entries to zero;
for $n\ge1$ the largest label is a column.

\begin{definition}[Label sets of a tableau]\label{def:sets}
  For an EW-tableau $T$ with row set $R$ and column set $C$, let
  $X(T)$ be the set of $c\in C$ such that $T(r,c)=0$ for some $r\in R$ with
  $r<c$ (the columns that contain a 0; \texttt{cols\penalty5000{}With\penalty5000{}Zero}), and
  $Z(T)=C\smallsetminus X(T)$ (the all-1 columns; \texttt{allOneCols}). Let $Y(T)$
  be the set of $r\in R$ such that $T(r,c)=1$ for some $c\in C$ with $r<c$
  (the rows below the top row that contain a 1; \texttt{rowsWithOne}), and
  $W(T)=R\smallsetminus Y(T)$ (the all-0 rows; \texttt{allZeroRows}). We write
  $R(T)$ for $R$ (\texttt{nonTopRows}).
\end{definition}

These four partition $[n]$; below, rows are non-top rows.

\begin{definition}[Statistics of permutations]\label{def:perm}
  Let $\pi=a_1\cdots a_n\in S_n$. A letter $a_{i+1}$ is a \emph{descent
  bottom} if $a_i>a_{i+1}$, an \emph{ascent top} if $a_i<a_{i+1}$, and a
  \emph{big-descent bottom} if $a_i\ge a_{i+1}+2$; the sets of these letters
  are $\mathrm{DB}(\pi)$, $\mathrm{AT}(\pi)$ and $\mathrm{BDB}(\pi)$
  (\texttt{descent\penalty5000{}Bottoms}, \texttt{ascentTops}, \texttt{big\penalty5000{}Descent\penalty5000{}Bottoms}).
  A letter is a \emph{right-to-left minimum} if it is smaller than every
  letter to its right, and a \emph{right-to-left maximum} if it is larger than
  every letter to its right; the sets are $\mathrm{RLmin}(\pi)$ and
  $\mathrm{RLmax}(\pi)$ (\texttt{rtlMinima}, \texttt{rtlMaxima}). For
  $\tau\in S_n$, the set of \emph{deficiency values} is
  $\mathrm{Def}(\tau)=\{y : y<\tau^{-1}(y)\}$, the set of \emph{excedance
  values} is $\mathrm{Exc}(\tau)=\{y : \tau^{-1}(y)<y\}$, and
  $\mathrm{Fix}(\tau)$ is the set of fixed points (\texttt{defValues},
  \texttt{excValues}, \texttt{fixedPoints}).
\end{definition}

\begin{definition}[Eulerian numbers]\label{def:eulerian}
  The numbers $A(n,k)$, for integers $n,k\ge 0$, are defined by $A(0,0)=1$,
  $A(0,k+1)=0$, $A(n+1,0)=1$ and
  \[
    A(n+1,k+1)=(k+2)\,A(n,k+1)+(n-k)\,A(n,k),
  \]
  where $n-k$ is read as $0$ when $k>n$ (\texttt{eulerian\penalty5000{}Number}).
\end{definition}

\begin{proposition}[Excedances]\label{prop:eulerian}
  For all integers $n,k\ge 0$, the number of $\tau\in S_n$ with
  $|\mathrm{Exc}(\tau)|=k$ equals $A(n,k)$.
\end{proposition}

\begin{proof}
In a permutation of $[n]$ with $k$ descents, inserting $n+1$ between the letters of a
descent or at the end preserves $k$ ($k+1$ gaps). The other $n-k$ gaps
add one descent. Thus descent counts satisfy the Eulerian recurrence
and initial values. The bijection $F$ sends $\mathrm{DB}$ to $\mathrm{Def}$
(Lemma~\ref{lem:cut} and proof of Lemma~\ref{lem:cutexc}). Reversing arrows gives
$\mathrm{Exc}(\tau^{-1})=\tau^{-1}(\mathrm{Def}(\tau))$, hence equal sizes.
\end{proof}

\begin{definition}[The word $\Psi(T)$]\label{def:psi}
  Let $T\in\mathrm{EW}_n$. Keep a set $S$ of \emph{remaining} labels,
  initially $[n]$. A remaining column is \emph{free} if it has no entry 1 in a
  remaining row, and a remaining row is \emph{free} if it has no entry 0 in a
  remaining column. Repeat the following two steps until no label remains:
  write down the free columns in increasing order of their labels and remove
  them from $S$; then write down the free rows in decreasing order of their
  labels and remove them from $S$. The word written is $\Psi(T)$
  (\texttt{psiList}, \texttt{psiFun}).
\end{definition}

This is Definition~7 of~\cite{sss2018}, whose orders read right to left
for columns and bottom to top for rows.

\begin{definition}[The cut map $F$ and the map $\tau$]\label{def:tau}
  Let $\pi\in S_n$. Cut the word $\pi$ after each of its right-to-left minima
  into \emph{pieces}. The permutation $F(\pi)\in S_n$ has one cycle for each
  piece $b_1b_2\cdots b_m$, namely $b_1\mapsto b_2\mapsto\dots\mapsto
  b_m\mapsto b_1$ (\texttt{foataCutFun}). For $T\in\mathrm{EW}_n$ we put
  $\tau(T)=F(\Psi(T))$ (\texttt{tauBij}).
\end{definition}

\begin{definition}[Orientations and the connected beta invariant]\label{def:graph}
  Let $G$ be a finite simple graph. An \emph{orientation} of $G$ chooses a
  direction for every edge; it is \emph{acyclic} if it has no directed cycle.
  A vertex is a \emph{source} if no edge points into it and a \emph{sink} if
  no edge points out of it. For vertices $u$ and $v$, the number of acyclic
  orientations of $G$ in which $u$ is the only source and $v$ is the only sink
  is $U(G;u,v)$ (\texttt{bipolar\penalty5000{}Count}). The chromatic polynomial of $G$ is
  $\chi_G(x)=\sum_{S\subseteq E(G)}(-1)^{|S|}x^{k(S)}$, where $k(S)$ is the
  number of connected components of the graph with vertex set $V(G)$ and edge
  set $S$ (\texttt{chromPoly}), and
  \[
    b(G)=(-1)^{|V(G)|}\,\chi_G'(1)
  \]
  (\texttt{betaInv}). For disjoint finite sets $C$ and $R$ of positive
  integers, the \emph{Ferrers graph} $\mathcal{F}(C,R)$ has the vertices
  $t_0$ (the top row), the columns $c\in C$ and the rows $r\in R$; $t_0$ is
  joined to every column, and a row $r$ is joined to a column $c$ exactly when
  $r<c$ (\texttt{ferrers\penalty5000{}Graph\penalty5000{}On}).
\end{definition}

We use $b$ only on connected graphs of order at least two, where it equals
Crapo's beta invariant (Definition~3.25 of~\cite{yang2026}). On $K_2\sqcup K_1$
they give $-1$ and $+1$ respectively. Yang requires an edge. On $K_1$,
$b=-1$ while the empty matroid's rank sum gives $0$.
Write $\mathrm{EW}(C,R)$ for tableaux with columns $C$ and non-top rows $R$.
Increasing relabellings preserve order but can change the gaps that define big descents.

\section{Proof of the main results}\label{sec:proofs}

\subsection{The word of a tableau}

Orient the Ferrers graph of $T\in\mathrm{EW}_n$ as in~\cite{sss2018}: the
edge between row $r$ and column $c$ points $r\to c$ if $T(r,c)=0$ and
$c\to r$ if $T(r,c)=1$, and every column points to $t_0$. In this bipartite graph, any shortest directed cycle avoids $t_0$ (out-degree
$0$) and has even length $2k\ge 4$. If $k\ge 3$, the row $r^*$ with smallest
label on the cycle has largest column neighbourhood. It therefore meets every
column on the cycle, including some non-consecutive column $c$. Either
orientation of $\{r^*,c\}$ splits the cycle into two shorter cycles, one
directed, contradicting minimality. Hence any shortest directed cycle has
length~$4$ (cf.\ Section~4 of~\cite{evw2004}), which condition~(3) excludes;
the orientation is acyclic with sole sink $t_0$. In
Definition~\ref{def:psi} a remaining label is free exactly when no edge
points from it to a remaining label, so some label is free while any
remain. No row is free at the start, by condition~(2); removing columns
does not change which columns are free, nor removing rows which rows are.
So the passes alternate between columns and rows, each is
non-empty while labels remain, and $\Psi(T)\in S_n$.

\begin{lemma}[Rows below the top row are descent bottoms]\label{lem:rows}
  For every $T\in\mathrm{EW}_n$, $R(T)=\mathrm{DB}(\Psi(T))$.
\end{lemma}

\begin{proof}
Row passes decrease and column passes increase. The first row $r$ of a row
pass has just lost a zero in a column $c>r$, so the largest column, written
just before $r$, exceeds $r$. The first column $c$ of a later column pass
has just lost a one in a row $r<c$, so the letter before it, the smallest
row of its pass, is smaller. This is Proposition~11 of~\cite{sss2018}.
\end{proof}

\begin{lemma}[Cell rule]\label{lem:cell}
  Let $T\in\mathrm{EW}_n$, $r\in R(T)$ and $c\notin R(T)$ with $r<c$. Then
  $T(r,c)=1$ if and only if $r$ stands to the left of $c$ in the word
  $\Psi(T)$.
\end{lemma}

\begin{proof}
A one keeps $c$ from being free while $r$ remains, and a zero keeps $r$
from being free while $c$ remains (Corollary~14 of Selig, Smith and
Steingr\'imsson~\cite{sss2018}).
\end{proof}

\begin{definition}[The tableau $T_\pi$]\label{def:tpi}
  Let $\pi\in S_n$. The filling $T_\pi$ has the row set $\mathrm{DB}(\pi)$, a
  top row of 1s, and the entries given by the rule of Lemma~\ref{lem:cell}:
  $T_\pi(r,c)=1$ if $r$ stands to the left of $c$ in $\pi$, and
  $T_\pi(r,c)=0$ otherwise. It is an EW-tableau of size $n$
  (\texttt{psiInvFun}; the Lean definition carries the proofs of
  conditions~(1) to~(3)).
\end{definition}

The head of the decreasing run of a descent bottom $r$ is a larger column,
which supplies the required zero. A forbidden rectangle on rows would force
its four labels to precede each other cyclically, and the top row has no
zero.

\begin{proposition}[Every word is reached]\label{prop:psibij}
  For every $\pi\in S_n$, $\Psi(T_\pi)=\pi$, where $T_\pi$ is the EW-tableau
  of Definition~\ref{def:tpi}.
\end{proposition}

\begin{proof}
The empty word takes no passes. Otherwise the first letter is a column
since it cannot be a descent bottom. Column blocks increase and row blocks decrease.
At either pass the leading block is free since all remaining labels of the
other kind lie to its right. Each later column block is blocked by the
smaller row just before it, each later row block by the larger column
just before it. Induction recovers $\pi$.
\end{proof}

By Lemmas~\ref{lem:rows} and~\ref{lem:cell} a tableau is determined by its
word (\lean{psiFun\ub injective}), so $\Psi$ is a bijection (\texttt{Psi};
Proposition~12 of~\cite{sss2018}) and $|\mathrm{EW}_n|=n!$
(\lean{card\ub ewTableau}); Proposition~\ref{prop:psibij} avoids the
cardinality appeal of~\cite{sss2018}.

\begin{lemma}[Zero-columns in the word]\label{lem:zerocols}
  For every $T\in\mathrm{EW}_n$, with $\pi=\Psi(T)$,
  \[
    X(T)=[n]\smallsetminus\bigl(\mathrm{DB}(\pi)\cup\mathrm{RLmin}(\pi)\bigr).
  \]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:cell}, a column $c$ lies in $X(T)$ exactly when a row
$r<c$ stands to its right. A right-to-left minimum has no smaller letter to
its right; otherwise the first smaller letter to the right of $c$ follows a
larger letter, so it is a descent bottom and a row.
\end{proof}

Also $Z(T)=\mathrm{RLmin}(\pi)\smallsetminus\mathrm{DB}(\pi)$,
$Y(T)=\mathrm{DB}(\pi)\smallsetminus\mathrm{RLmax}(\pi)$ and
$W(T)=\mathrm{DB}(\pi)\cap\mathrm{RLmax}(\pi)$
(\lean{psi\ub allOneCols\ub eq}, \lean{psi\ub rowsWithOne\ub eq}): a row $r$
has a $1$ if and only if a larger column lies to its right in $\pi$
(Lemma~\ref{lem:cell}), and the first larger letter to its right follows a
smaller one, hence is a column.

\subsection{The cut map and the proof of Theorems~\ref{thm:conj53} and~\ref{thm:threesets}}

\begin{lemma}[Excedance values after the cut]\label{lem:cutexc}
  For every $\pi\in S_n$,
  \[
    \mathrm{Exc}(F(\pi))=[n]\smallsetminus\bigl(\mathrm{DB}(\pi)\cup
    \mathrm{RLmin}(\pi)\bigr).
  \]
\end{lemma}

\begin{proof}
A piece ends at its smallest letter $m$, since the rightmost letter of the
piece smaller than $m$ would itself be a right-to-left minimum, and the successive
minima increase, so no piece begins with a descent bottom. Inside a piece
the arrow into a later letter comes from its predecessor and falls exactly
at a descent bottom; the arrow into the first letter comes from $m$ and
rises unless the piece is a singleton. As a result,
$\mathrm{Def}(F(\pi))=\mathrm{DB}(\pi)$, the fixed points are
$\mathrm{RLmin}(\pi)\smallsetminus\mathrm{DB}(\pi)$, and all other letters
receive a rising arrow.
\end{proof}

\begin{lemma}[The cut map is a bijection]\label{lem:cut}
  For every $n\ge 0$, the map $F\colon S_n\to S_n$ is a bijection.
\end{lemma}

\begin{proof}
Write each cycle with its smallest letter last, order the cycles by that
letter and concatenate (\texttt{foata\penalty5000{}Uncut\penalty5000{}Fun}). The last letters are the
right-to-left minima, so $F$ returns the permutation; conversely the pieces
of $\pi$ are the cycles of $F(\pi)$ in this form.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threesets}]
  The map $\tau=F\circ\Psi$ is a bijection by
  Proposition~\ref{prop:psibij}, the injectivity argument following it
  and Lemma~\ref{lem:cut}. Let
  $\pi=\Psi(T)$. Then $R(T)=\mathrm{DB}(\pi)=\mathrm{Def}(\tau(T))$ by
  Lemma~\ref{lem:rows} and the proof of Lemma~\ref{lem:cutexc};
  $X(T)=\mathrm{Exc}(\tau(T))$ by Lemmas~\ref{lem:zerocols}
  and~\ref{lem:cutexc}; and
  $Z(T)=\mathrm{RLmin}(\pi)\smallsetminus\mathrm{DB}(\pi)=\mathrm{Fix}(\tau(T))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conj53}]
  By Theorem~\ref{thm:threesets}, $\tau$
  maps the tableaux with $|X(T)|=k$ bijectively to the permutations with
  $|\mathrm{Exc}|=k$, and there are $A(n,k)$ of these by
  Proposition~\ref{prop:eulerian}.
\end{proof}

\begin{corollary}[Excedance form]\label{cor:excform}
  For all integers $n,k\ge 0$, the number of $T\in\mathrm{EW}_n$ with
  $|X(T)|=k$ equals the number of $\tau\in S_n$ with exactly $k$ indices $x$
  such that $x<\tau(x)$.
\end{corollary}

\begin{corollary}[Rows and zero-columns jointly]\label{cor:joint}
  For all integers $n,r,c\ge 0$, the number of $T\in\mathrm{EW}_n$ with
  $|R(T)|=r$ and $|X(T)|=c$ equals the number of $\tau\in S_n$ with
  $|\mathrm{Def}(\tau)|=r$ and $|\mathrm{Exc}(\tau)|=c$.
\end{corollary}

Both follow from Theorem~\ref{thm:threesets}; the first is the wording of
Conjecture~53, and inversion makes the second symmetric
(\lean{ew\ub joint\ub row\ub col0\ub symm}).

\paragraph{Relation to $\mathrm{DE}$.}
For $n\ge 1$ let $\sigma=\mathrm{DE}(\Psi(T))$ (Propositions~6 and~12
of~\cite{sss2018}). Their pre-Algorithm~19 rule (Algorithm~4.2 in arXiv~v2)
for $m(i)=\sigma^{-1}(i)$ on $0\pi$ sends non-minima to their right neighbour
and right-to-left minima to the letter after the preceding minimum, matching
$F$, so $\tau(T)=F(\Psi(T))=\sigma^{-1}$ pointwise. Under inversion,
Propositions~11 and~36 of~\cite{sss2018} thus yield $R(T)$, $Z(T)$ and $X(T)$
pointwise; our Lean proof uses $\Psi$ and $F$ directly without formalizing
$\mathrm{DE}$.

\subsection{The set-valued law: sources}

For disjoint $A,B\subseteq[n]$ let $N(A,B)$ count the $T\in\mathrm{EW}_n$
with $X(T)=A$ and $Y(T)=B$, let $P(A,B)$ count the $s\in S_n$ with
$\mathrm{AT}(s)=A$ and $\mathrm{BDB}(s)=B$, and let
$D=[n]\smallsetminus(A\cup B)$. When $T$ has a column, the sources of its
orientation are the elements of $Z(T)\cup W(T)$
(two lemmas in the Lean file \texttt{Defs.lean}).

\begin{lemma}[Step 1: the sources are ordered]\label{lem:sources}
  Let $T$ be an EW-tableau on a finite totally ordered set of labels. If
  $z\in Z(T)$ and $w\in W(T)$, then $z<w$.
\end{lemma}

\begin{proof}
If $w<z$, the cell $(w,z)$ would hold $1$ in the all-one column and $0$ in
the all-zero row.
\end{proof}

A tableau with a label has a source
(\lean{ew\ub has\ub source\ub of\ub nonempty}), since the last letter of its
word is a right-to-left minimum and maximum. For disjoint finite $C,R$ and
a label $d$, let $\mathrm{Der}(C,R)$ count $T\in\mathrm{EW}(C,R)$ with
$Z(T)=\emptyset$ (\texttt{derCount}), $c_1(C,R;d)$ those with
$W(T)=\emptyset$ and $d<z$ for all $z\in Z(T)$ (\texttt{c1Count}), and
$c_2(C,R;d)$ those with $Z(T)=\emptyset$ and $w<d$ for all $w\in W(T)$
(\texttt{c2Count}).

\begin{proposition}[Step 2: stripping the sources]\label{prop:step2}
  Let $n\ge 1$ and let $A,B\subseteq[n]$ be disjoint with $n\in A$. Then
  \[
    N(A,B)=\sum_{d\in D}\bigl(c_1(A,B;d)+c_2(A,B;d)\bigr).
  \]
\end{proposition}

\begin{proof}
Strip the sources, leaving $Q\in\mathrm{EW}(A,B)$ with every row retaining
a zero. By Lemma~\ref{lem:sources}, the removed labels split $D$ into columns
then rows. Restoring them creates no alternating rectangle. Added rows meet
$n$ but no added column. Each $z\in Z(Q)$ needs an added row $r<z$ and
each $w\in W(Q)$ an added column $c>w$. Both would force $c<r<z<w<c$
by the split and Lemma~\ref{lem:sources}. Since $Q$ contains $n$, it has a
source. Thus either the least added row $d$ satisfies $d<z$ for all such $z$
with $W(Q)=\emptyset$ ($c_1$), or the greatest added column $d$ satisfies
$w<d$ for all such $w$ with $Z(Q)=\emptyset$ ($c_2$). Each choice fixes
the split and suffices.
\end{proof}

If $n\in B$ then $N(A,B)=0$, as $n$ is never a row
(\lean{ew\ub count\ub last\ub mem\ub B}). If $n\in D$, $n$ is an all-one
column, so $W(T)=\emptyset$ (Lemma~\ref{lem:sources}), all of $D$ consists of
all-one columns, every row has a $1$ in column $n$, and deleting $D$ leaves any
tableau with $Z=\emptyset$, giving $N(A,B)=\mathrm{Der}(A,B)$
(\lean{ew\ub count\ub last\ub mem\ub D}).

\subsection{The set-valued law: the permutation side}\label{sec:perm}

For $s\in S_n$ with $n\ge 1$, let $\rho=\rho(s)$ be the permutation with
$\rho(x)=F(s)(x+1)$ for $x<n$ and $\rho(n)=F(s)(1)$ (\texttt{rhoBij}), a
bijection of $S_n$ with
\[
  \mathrm{AT}(s)=\mathrm{Exc}(\rho),\qquad
  \mathrm{BDB}(s)=\mathrm{Def}(\rho)\smallsetminus\{\rho(n)\}
\]
(\lean{rhoBij\ub ascentTops}, \lean{rhoBij\ub bigDescentBottoms}). To see
this, take $p=F(s)^{-1}(y)$. If $p=1$, then $y=\rho(n)$ is the first letter
of $s$, and it is neither an ascent top, a big-descent bottom, nor an
excedance value of $\rho$. If $p\ge 2$, then $\rho^{-1}(y)=p-1$, so
$y$ is an excedance value exactly when $p\le y$ and a deficiency value
exactly when $p\ge y+2$; by the proof of Lemma~\ref{lem:cutexc}, $p$ is the
letter before $y$ in $s$, or $y$ begins a later piece, $p\le y$, and $y$ is
an ascent top. Consequently $P(A,B)$ counts the $\rho\in S_n$ with
$\mathrm{Exc}(\rho)=A$ and $\mathrm{Def}(\rho)\smallsetminus\{\rho(n)\}=B$.
For disjoint $C,R\subseteq[n]$, the permutations with
$\mathrm{Exc}=C$ and $\mathrm{Def}=R$ fix the other labels and permute
$C\cup R$ without fixed points, so Theorem~\ref{thm:threesets} on $C\cup R$
counts them by $\mathrm{Der}(C,R)$
(\lean{card\ub perm\ub exc\ub def\ub eq\ub derCount},
\lean{ew\ub derangement\ub count\ub eq\ub perm}).

\begin{proposition}[Step 3: removing the largest letter]\label{prop:step3}
  Let $n\ge 1$ and let $A,B\subseteq[n]$ be disjoint with $n\in A$. Put
  $A'=A\smallsetminus\{n\}$. Then
  \[
P(A,B)=\sum_{d\in D}\Bigl(\mathrm{Der}(A'\cup\{d\},B) +\mathrm{Der}(A',B\cup\{d\})+\mathrm{Der}(A',B)\Bigr).
\]
\end{proposition}

\begin{proof}
Write $u=\rho^{-1}(n)$ and $d=\rho(n)$. Both are below $n$, so $d$ is
deficient and outside $B$, hence in $D$. Fix $n$ and send $u$ to $d$.
Among the other values only $d$ can change status. It becomes an excedance,
stays deficient or becomes fixed as $u<d$, $u>d$ or $u=d$. Reinserting
$n$ before $d$ in its cycle inverts each case.
\end{proof}

If $n\in B$, $P(A,B)=0$ (\lean{perm\ub count\ub last\ub mem\ub B}); if
$n\in D$, $n$ is fixed and $P(A,B)=\mathrm{Der}(A,B)$
(\lean{perm\ub count\ub last\ub mem\ub D}).

\subsection{The set-valued law: one source and one sink}

\begin{theorem}[Greene and Zaslavsky]\label{thm:gz}
  Let $G$ be a connected finite simple graph with at least $2$ vertices, and
  let $u$ and $v$ be adjacent vertices of $G$. Then $U(G;u,v)=b(G)$.
\end{theorem}

Yang states this as Theorem~3.26 of~\cite{yang2026} (crediting Greene and
Zaslavsky) with the same normalization on connected graphs with at least two
vertices. The library proves it by deletion--contraction; we give a colouring
proof.

\begin{proof}
Write $m=|V(G)|$. The subset expansion counts proper colourings by
inclusion--exclusion over monochromatic edges. Splitting a proper
$(q+1)$-colouring of $H$ by the independent last-colour class $I$ gives
$\chi_H(q+1)=\sum_I\chi_{H-I}(q)$ and, by colour symmetry,
$\sum_{I\ni v}\chi_{H-I}(q)=\chi_H(q+1)/(q+1)$. For acyclic orientations
$a(H)$ ($a(\emptyset)=1$), prescribing a nonempty independent sink set $I$
forces edges into $I$ and leaves an acyclic orientation on $H-I$, so
inclusion--exclusion yields $\sum_I(-1)^{|I|}a(H-I)=0$ for $V(H)\neq\emptyset$.
Evaluating at $q=-1$ gives $\sum_I\chi_{H-I}(-1)=\chi_H(0)=0$ with
$\chi_\emptyset(-1)=1$, so induction gives $a(H)=(-1)^{|V(H)|}\chi_H(-1)$.
For unique sink $v$, inclusion--exclusion over independent sink sets $I\ni v$
gives $a_v(H)=\sum_{I\ni v}(-1)^{|I|-1}a(H-I)=(-1)^{|V(H)|-1}\sum_{I\ni v}\chi_{H-I}(-1)
=(-1)^{|V(H)|-1}[q]\chi_H(q)$, since $\chi_H(0)=0$ implies
$\chi_H(q+1)/(q+1)\big|_{q=-1}=\chi_H'(0)=[q]\chi_H(q)$.

Now fix unique sink $v$ and require unique source $u$. Each independent source
set $I\ni u$ excludes $v$ by adjacency; orienting edges out of $I$ creates no
sink in $I$ (as $G$ is connected, $m\ge 2$) and preserves unique sink $v$ on
$G-I$. Inclusion--exclusion over $I\ni u$ gives
\begin{align*}
  U(G;u,v)&=\sum_{I\ni u}(-1)^{|I|-1}(-1)^{m-|I|-1}[q]\chi_{G-I}(q)\\
          &=(-1)^m[q]\sum_{I\ni u}\chi_{G-I}(q)
           =(-1)^m[q]\,\frac{\chi_G(1+q)}{1+q}.
\end{align*}
As $\chi_G(1)=0$, $\chi_G(1+q)=\chi_G'(1)\,q+O(q^2)$, so dividing by $1+q$
leaves linear coefficient $\chi_G'(1)$ and $U(G;u,v)=(-1)^m\chi_G'(1)=b(G)$.
\end{proof}

\begin{lemma}[A source that is not adjacent to the sink]\label{lem:dom}
  Let $G$ be a connected finite simple graph, and let $d\ne t$ be
  non-adjacent vertices such that $d$ has a neighbour and every neighbour of
  $d$ is a neighbour of $t$. Then $U(G;d,t)=b(G)+b(G-d)$, where $G-d$ is $G$
  with the vertex $d$ deleted.
\end{lemma}

\begin{proof}
Adding the edge $e=\{d,t\}$ pointing into $t$ creates no cycle, since
nothing leaves $t$; removing it creates no source or sink, since $d$ points
to a neighbour $w$ and $w$ points to $t$. Theorem~\ref{thm:gz} gives
$U(G;d,t)=U(G+e;d,t)=b(G+e)$. Deleting $e$ gives $G$, and contracting it
gives $G-d$, because the neighbours of $d$ are neighbours of $t$; the
derivative at one of chromatic deletion--contraction, where contraction
removes a vertex, gives $b(G+e)=b(G)+b(G-d)$.
\end{proof}

\begin{proposition}[Step 4: term by term]\label{prop:step4}
  Let $n\ge 1$, let $A,B\subseteq[n]$ be disjoint with $n\in A$, let $d\in D$
  and $A'=A\smallsetminus\{n\}$. Then
  \[
c_1(A,B;d)+c_2(A,B;d)=\mathrm{Der}(A'\cup\{d\},B) +\mathrm{Der}(A',B\cup\{d\})+\mathrm{Der}(A',B).
\]
\end{proposition}

\begin{proof}
Put $G'=\mathcal{F}(A\cup\{d\},B)$ and $G''=\mathcal{F}(A,B\cup\{d\})$.
$G'$, $G''$ and $G''-d$ are connected via $n$ and $t_0$. In the sole-sink
correspondence the sources are $Z\cup W$. Adding all-one column $d$ in
$c_2$ or all-zero row $d$ in $c_1$ meets every old source, leaving only
$d$. Conversely this sole source forces that constant line. Deleting it
can expose only all-zero rows $w<d$ or all-one columns $z>d$, respectively.
Thus $c_2=U(G';d,t_0)$ and $c_1=U(G'';d,t_0)$. The same column argument
at $n$ identifies the three derangement terms with $U(G';n,t_0)$,
$U(G'';n,t_0)$ and $U(G''-d;n,t_0)$. By Theorem~\ref{thm:gz} these equal
the respective beta invariants and $c_2=b(G')$. In $G''$, row $d$ misses
$t_0$ and every neighbour of $d$ meets $t_0$, so Lemma~\ref{lem:dom}
gives $c_1=b(G'')+b(G''-d)$.
\end{proof}

On the path $d$, $c$, $t_0$ with source row $d$, $b=0$; deleting $d$ leaves an
edge with $b=1$, matching its one bipolar orientation.

\begin{proof}[Proof of Theorem~\ref{thm:setlaw} and
  Corollary~\ref{cor:countlaw}]
  If $n\in B$, both $N(A,B)$ and $P(A,B)$ are $0$. If $n\in D$, both equal
  $\mathrm{Der}(A,B)$. If $n\in A$, Propositions~\ref{prop:step2},
  \ref{prop:step4} and~\ref{prop:step3} give $N(A,B)=P(A,B)$. The sets $X(T)$
  and $Y(T)$ are disjoint, as are $\mathrm{AT}(s)$ and
  $\mathrm{BDB}(s)$, so summing over pairs $(A,B)$ with $|A|=j$,
  $|B|=k$ gives the corollary.
\end{proof}

\begin{corollary}[Word form]\label{cor:wordform}
  For every integer $n\ge 1$ and all disjoint $A,B\subseteq[n]$, the number of
  $\pi\in S_n$ with
  $[n]\smallsetminus(\mathrm{DB}(\pi)\cup\mathrm{RLmin}(\pi))=A$ and
  $\mathrm{DB}(\pi)\smallsetminus\mathrm{RLmax}(\pi)=B$ equals the number of
  $s\in S_n$ with $\mathrm{AT}(s)=A$ and $\mathrm{BDB}(s)=B$.
\end{corollary}

This is Theorem~\ref{thm:setlaw} under $\Psi$, by
Lemma~\ref{lem:zerocols} and the formula for $Y(T)$.

\section{Finite comparisons}\label{sec:computation}

Cell fillings enumerated from Definition~\ref{def:ew} for
$n=\val{sweep_first}$ through $n=\val{sweep_last}$ give $n!$ distinct words
and images per size, and all $\val{point_total}$ tableaux satisfy the three set
identities of Theorem~\ref{thm:threesets} and
$\tau(T)=(\mathrm{DE}(\Psi(T)))^{-1}$; the empty size is outside the sweep.
Every permutation of these sizes satisfies the two complement translations
of Section~\ref{sec:prior}, and the two triples of Ma, Qi, Yeh and Yeh have
identical multiplicities.

\begin{table}[!htb]\papertablefit{1}
\centering
\caption{Tableaux by number $k$ of zero-columns, for $k=0$ to $n-1$; the
counts agree with the Eulerian recurrence.}\label{tab:marginal}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlr@{}}
\toprule $n$ & Counts in increasing $k$ & $n!$ \\ \midrule
\valtable{eulerian_rows}
\bottomrule
\end{tabular}
\end{table}

Each fraction in Table~\ref{tab:classes} counts unequal multiplicities over the union of the
occupied classes; replacing big-descent bottoms by all descent
bottoms (DB), or ascent tops by ascent bottoms (AB), changes it.
Through Corollary~\ref{cor:wordform}, at $n=\val{word_size}$,
$\val{word_differ}$ of $\val{word_classes}$ classes differ over
$\val{word_perms}$ permutations.

\begin{table}[!htb]\papertablefit{2}
\centering
\caption{Joint class comparisons. Right: counts at
$n=\val{matrix_size}$, with $|X|$ by row and $|Y|$ by column from zero.}\label{tab:classes}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrr@{}}
\toprule $n$ & Stated & DB & AB \\ \midrule
\valtable{class_rows}
\bottomrule
\end{tabular}\;\;
{\setlength{\arraycolsep}{2.5pt}$\begin{pmatrix}
\valtable{count_matrix}
\end{pmatrix}$}
\end{table}

For $n=\val{step_first}$ to $\val{step_last}$ and all disjoint pairs,
Steps~2--4 and the easy cases match direct counts: triples $(A,B,d)$ with
$n\in A$ number $\val{triples}$ by size (nonzero deleted-vertex term in
$\val{corrections}$), and the added-largest-column identity holds on
$\val{added_pairs}$ pairs. On all $\val{graph_total}$ connected labelled graphs
of orders $\val{graph_first}$--$\val{graph_last}$ ($\val{graph_orders}$), the
adjacent formula holds on $\val{adjacent_pairs}$ ordered pairs and the
dominated one on $\val{dominated_pairs}$; on the triangle with $d=t$ the count
is $\val{tri_count}$ against beta terms $\val{tri_beta}$ and $\val{tri_rest}$,
showing Lemma~\ref{lem:dom} needs $d\ne t$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Ew\penalty5000{}Tableaux\penalty5000{}Eulerian} ($163$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $20$ of $20$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-04-000024. Statement audit: 20/20 exact (automated check only). Witnesses (Sanity.lean via EwTableauxEulerian/receipt.json; EwTableauxEulerian/axioms.out): 11 of 20 selected binder-inhabitation checks and 3 selected standalone sanity checks recorded in the committed Lean receipt (no third-party replay recorded in this build).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($55$ definitions, $20$ theorem signatures), $11$ of $20$ selected binder-inhabitation checks and $3$ selected standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/ew-tableaux-zero-columns}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}04-\allowbreak{}000024}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:conj53}: For every integer $n \ge 1$ and every integer $k \ge 0$, the number of EW-tableaux T of size n with exactly k columns\ldots{} & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}conjecture53\_\allowbreak{}all\_\allowbreak{}n} \\
Theorem~\ref{thm:threesets}: One bijection, three sets & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}tau\penalty1000{}Bij\_\allowbreak{}three\_\allowbreak{}sets} \\
Theorem~\ref{thm:setlaw}: Set-valued law & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}ew\_\allowbreak{}set\_\allowbreak{}valued\_\allowbreak{}law} \\
Corollary~\ref{cor:countlaw}: Count law & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}ew\_\allowbreak{}count\_\allowbreak{}law} \\
Proposition~\ref{prop:eulerian}: Excedances & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}card\_\allowbreak{}perm\_\allowbreak{}exc\penalty1000{}Count\_\allowbreak{}eq\_\allowbreak{}eulerian\penalty1000{}Number} \\
Lemma~\ref{lem:rows}: Rows below the top row are descent bottoms & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}psi\_\allowbreak{}non\penalty1000{}Top\penalty1000{}Rows} \\
Lemma~\ref{lem:cell}: Cell rule & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}psi\_\allowbreak{}cell\_\allowbreak{}one\_\allowbreak{}iff} \\
Proposition~\ref{prop:psibij}: Every word is reached & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}psi\penalty1000{}Fun\_\allowbreak{}psi\penalty1000{}Inv\penalty1000{}Fun} \\
Lemma~\ref{lem:zerocols}: Zero-columns in the word & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}psi\_\allowbreak{}cols\penalty1000{}With\penalty1000{}Zero\_\allowbreak{}eq} \\
Lemma~\ref{lem:cutexc}: Excedance values after the cut & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}foata\penalty1000{}Cut\penalty1000{}Fun\_\allowbreak{}exc\penalty1000{}Values} \\
Lemma~\ref{lem:cut}: The cut map is a bijection & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}foata\penalty1000{}Cut\penalty1000{}Fun\_\allowbreak{}bijective} \\
Corollary~\ref{cor:excform}: Excedance form & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}conjecture53\_\allowbreak{}eq\_\allowbreak{}exc\penalty1000{}Count} \\
Corollary~\ref{cor:joint}: Rows and zero-columns jointly & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}ew\_\allowbreak{}joint\_\allowbreak{}row\_\allowbreak{}col0\_\allowbreak{}eq\_\allowbreak{}def\_\allowbreak{}exc} \\
Lemma~\ref{lem:sources}: Step 1: the sources are ordered & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}ew\_\allowbreak{}sources\_\allowbreak{}ordered} \\
Proposition~\ref{prop:step2}: Step 2: stripping the sources & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}ew\_\allowbreak{}count\_\allowbreak{}last\_\allowbreak{}mem\_\allowbreak{}A} \\
Proposition~\ref{prop:step3}: Step 3: removing the largest letter & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}perm\_\allowbreak{}count\_\allowbreak{}last\_\allowbreak{}mem\_\allowbreak{}A} \\
Theorem~\ref{thm:gz}: Greene and Zaslavsky & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}greene\_\allowbreak{}zaslavsky\_\allowbreak{}unique\_\allowbreak{}source\_\allowbreak{}sink} \\
Lemma~\ref{lem:dom}: A source that is not adjacent to the sink & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}unique\_\allowbreak{}source\_\allowbreak{}sink\_\allowbreak{}nonadj\_\allowbreak{}dom} \\
Proposition~\ref{prop:step4}: Step 4: term by term & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}step4\_\allowbreak{}term\_\allowbreak{}identity} \\*
Corollary~\ref{cor:wordform}: Word form & Lean Kernel & \texttt{Ew\penalty1000{}Tableaux\penalty1000{}Eulerian.\allowbreak{}ew\_\allowbreak{}perm\_\allowbreak{}word\_\allowbreak{}law} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior work and scope}\label{sec:prior}
Ehrenborg and van~Willigenburg~\cite{evw2004} define Ferrers graphs
(Definition~1.1), then encode diagram borders by words $w$. The linear
coefficient of $\chi(w)$ is $(-1)^{|w|+1}[w]$ (Theorem~4.2).
Fix a row. By Corollary~4.5 the excedance set statistic $[w]$ counts
red--blue fillings of the diagram of $w$ with that row as the unique
all-red row, no all-blue column and
no two rows and two columns meeting in four boxes with red on one
diagonal and blue on the other. Choosing the top row and reading red as
$1$ gives EW-tableaux. Section~6 asks for a bijective proof.
Selig, Smith and Steingr\'imsson~\cite{sss2018} define EW-tableaux,
$\Psi$, its row and cell rules, $\mathrm{DE}$ (whose pre-Algorithm~19 rule
matches $F$, so Propositions~6, 11 and~36 already yield Conjecture~53
mathematically under that comparison) and Conjecture~53. Their proof of
Proposition~52 gives a count marginal matching one-rows with big descents,
without proving the joint $(X,Y)$ law. For the permutation count half, Ma, Ma,
Yeh and Yeh~\cite{mmyy2021} (Section~3, Theorem~6) give the trivariate
generating function for descents, big ascents and successions. At the
set-valued level, Theorem~9 of Ma, Qi, Yeh and Yeh~\cite{mqyy2024} equates the
distributions of $(\mathrm{bAsc},\mathrm{Des},\mathrm{Suc})$ and
$(\widehat{\mathrm{Exc}},\mathrm{Drop},\widehat{\mathrm{Fix}})$ (hats omitting
position~1); Section~3.3 proves the count form and omits set-valued details.
For $c(a)=n+1-a$, replace the word $s$ by $c\circ s$ and the permutation
$\rho$ by $c\circ\rho\circ c$, taking the omitted position $1$ to $n$.
This gives the cyclic-to-adjacency law
proved directly in Section~\ref{sec:perm}. Shankar's Theorem~4 proves it
bijectively~\cite{shankar2024}, and his Section~4.1 cycle-to-word map is
$F^{-1}$.

We read~\cite{sss2018} (journal and arXiv~v2) and~\cite{evw2004,mmyy2021,mqyy2024,shankar2024,yang2026}
in full; Greene and Zaslavsky was not read directly (credited via Theorem~3.26
of~\cite{yang2026} and Section~4 of~\cite{evw2004}). On 10~December 2026
(UTC) we searched Google Scholar, CORE, OEIS, arXiv, Hexagon, zbMATH,
MathOverflow, Math StackExchange and Zenodo for EW-tableaux, and OEIS also for
the Eulerian triangle; neither a proof of Conjecture~53 nor the tableau-side
set-valued $(A,B)$ law was found in these searches. OpenAlex and Semantic
Scholar (over their rate limits that day), books in print, paywalled full
texts, Stack Exchange comments, ResearchGate and OSF Preprints were not
searched, so we make no priority claim.

On $\pi=\Psi(T)$, writing $D=\mathrm{DB}(\pi)$, $L=\mathrm{RLmin}(\pi)$ and
$H=\mathrm{RLmax}(\pi)$, Section~\ref{sec:proofs} gives the word statistic
$(X,Y,Z,W)=([n]\smallsetminus(D\cup L),\,D\smallsetminus H,\,L\smallsetminus
D,\,D\cap H)$. This paper gives no direct bijection carrying $(X,Y)$ to ascent
tops and big-descent bottoms (nor a direct four-set refinement realizing those
two sets as its first two coordinates), and no single map behind both the
$(R,X)$ and $(X,Y)$ laws.

\section{Data availability and use of AI}\label{sec:data}
This paper's public repository contains the Lean~4 package (Lean and
Mathlib pinned at v4.35.0), its build receipt and its axiom transcript.
Its \texttt{paper/} folder contains \texttt{compute.py} and the two
modules it imports. The
committed build receipt covers all \val{stmt_lean} of the \val{stmt_total}
numbered statements bound in Section~\ref{sec:trust-boundary}, including all
\val{main_lean} of \val{main_total} main results
(Theorems~\ref{thm:conj53}--\ref{thm:setlaw} and Corollary~\ref{cor:countlaw})
and all four numbered abstract theorems (Theorems~\ref{thm:conj53}--\ref{thm:setlaw}
and~\ref{thm:gz}); independent kernel replay of this build is pending.
Theorem~\ref{thm:threesets} is bound here to \lean{tauBij\ub three\ub sets}
and exported in \texttt{Challenge.lean} as the equivalent relational statement
\lean{ew\ub three\ub sets\ub bijection}, fixing $\Psi$ and $F$ via
\lean{IsPsiWord} and \lean{IsFoataCut} (Proposition~\ref{prop:psibij}).
The Palomar comparator exports $14$ primary theorems from
\texttt{Challenge.lean}; the trust boundary tracks all \val{stmt_total}
numbered statements.
The Ferrers-diagram match and the pointwise identity
$F(\Psi(T))=(\mathrm{DE}(\Psi(T)))^{-1}$ are written comparisons outside the
Lean receipt. The original written proofs and discovery reviews
are absent, so this exposition draws on the Lean statements and the
evidence outline. Running \texttt{python3 compute.py} reproduces every
computed number in Sections~\ref{sec:intro} and~\ref{sec:computation}, and the
tables are typeset from its output. Earlier computational records (marginal
counts through $n=10$ and a pointwise check at $n=9$) are not rerun here, and
logs of those larger enumerations are absent. AI systems
generated and checked this work. No human mathematician has yet refereed
the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{added_pairs}{364}{%
  \ifstrequal{#1}{adjacent_pairs}{8588}{%
  \ifstrequal{#1}{class_first}{3}{%
  \ifstrequal{#1}{class_last}{8}{%
  \ifstrequal{#1}{corrections}{(0, 1, 2, 6, 24, 95)}{%
  \ifstrequal{#1}{dominated_pairs}{2542}{%
  \ifstrequal{#1}{ex_fall}{\{2,3,7\}}{%
  \ifstrequal{#1}{ex_fix}{\{1,6\}}{%
  \ifstrequal{#1}{ex_rise}{\{4,5,8\}}{%
  \ifstrequal{#1}{graph_first}{2}{%
  \ifstrequal{#1}{graph_last}{5}{%
  \ifstrequal{#1}{graph_orders}{(1, 4, 38, 728)}{%
  \ifstrequal{#1}{graph_total}{771}{%
  \ifstrequal{#1}{main_cert}{0}{%
  \ifstrequal{#1}{main_lean}{4}{%
  \ifstrequal{#1}{main_pct}{100}{%
  \ifstrequal{#1}{main_total}{4}{%
  \ifstrequal{#1}{main_written}{0}{%
  \ifstrequal{#1}{matrix_size}{5}{%
  \ifstrequal{#1}{point_total}{46{,}233}{%
  \ifstrequal{#1}{step_first}{1}{%
  \ifstrequal{#1}{step_last}{6}{%
  \ifstrequal{#1}{stmt_lean}{20}{%
  \ifstrequal{#1}{stmt_total}{20}{%
  \ifstrequal{#1}{sweep_first}{1}{%
  \ifstrequal{#1}{sweep_last}{8}{%
  \ifstrequal{#1}{tri_beta}{1}{%
  \ifstrequal{#1}{tri_count}{0}{%
  \ifstrequal{#1}{tri_rest}{1}{%
  \ifstrequal{#1}{triples}{(0, 1, 6, 27, 108, 405)}{%
  \ifstrequal{#1}{word_classes}{4310}{%
  \ifstrequal{#1}{word_differ}{0}{%
  \ifstrequal{#1}{word_perms}{362{,}880}{%
  \ifstrequal{#1}{word_size}{9}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{added_pairs}{three hundred sixty-four}{%
  \ifstrequal{#1}{adjacent_pairs}{eight thousand five hundred eighty-eight}{%
  \ifstrequal{#1}{class_first}{three}{%
  \ifstrequal{#1}{class_last}{eight}{%
  \ifstrequal{#1}{dominated_pairs}{two thousand five hundred forty-two}{%
  \ifstrequal{#1}{graph_first}{two}{%
  \ifstrequal{#1}{graph_last}{five}{%
  \ifstrequal{#1}{graph_total}{seven hundred seventy-one}{%
  \ifstrequal{#1}{main_cert}{zero}{%
  \ifstrequal{#1}{main_lean}{four}{%
  \ifstrequal{#1}{main_pct}{one hundred}{%
  \ifstrequal{#1}{main_total}{four}{%
  \ifstrequal{#1}{main_written}{zero}{%
  \ifstrequal{#1}{matrix_size}{five}{%
  \ifstrequal{#1}{point_total}{forty-six thousand two hundred thirty-three}{%
  \ifstrequal{#1}{step_first}{one}{%
  \ifstrequal{#1}{step_last}{six}{%
  \ifstrequal{#1}{stmt_lean}{twenty}{%
  \ifstrequal{#1}{stmt_total}{twenty}{%
  \ifstrequal{#1}{sweep_first}{one}{%
  \ifstrequal{#1}{sweep_last}{eight}{%
  \ifstrequal{#1}{tri_beta}{one}{%
  \ifstrequal{#1}{tri_count}{zero}{%
  \ifstrequal{#1}{tri_rest}{one}{%
  \ifstrequal{#1}{word_classes}{four thousand three hundred ten}{%
  \ifstrequal{#1}{word_differ}{zero}{%
  \ifstrequal{#1}{word_perms}{three hundred sixty-two thousand eight hundred eighty}{%
  \ifstrequal{#1}{word_size}{nine}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{class_rows}{%
\textbf{3} & $0/5$ & $5/7$ & $6/8$ \\
\textbf{4} & $0/16$ & $18/21$ & $25/28$ \\
\textbf{5} & $0/50$ & $58/62$ & $92/97$ \\
\textbf{6} & $0/154$ & $177/182$ & $326/336$ \\
\textbf{7} & $0/470$ & $528/534$ & $1148/1168$ \\
\textbf{8} & $0/1426$ & $1563/1570$ & $4055/4099$ \\
  }{%
  \ifstrequal{#1}{count_matrix}{1 & 0 & 0 & 0 & 0 \\ 4 & 12 & 8 & 2 & 0 \\ 6 & 32 & 28 & 0 & 0 \\ 4 & 22 & 0 & 0 & 0 \\ 1 & 0 & 0 & 0 & 0}{%
  \ifstrequal{#1}{eulerian_rows}{%
\textit{1} & $1$ & 1 \\
\textit{2} & $1,\,1$ & 2 \\
\textit{3} & $1,\,4,\,1$ & 6 \\
\textit{4} & $1,\,11,\,11,\,1$ & 24 \\
\textit{5} & $1,\,26,\,66,\,26,\,1$ & 120 \\
\textit{6} & $1,\,57,\,302,\,302,\,57,\,1$ & 720 \\
\textit{7} & $1,\,120,\,1191,\,2416,\,1191,\,120,\,1$ & 5040 \\
\textit{8} & $1,\,247,\,4293,\,15619,\,15619,\,4293,\,247,\,1$ & 40320 \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}%
}